\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18334A}
\definecolor{accent}{HTML}{00675F}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Core Size of Weighted Range LIS with Restricted Weights},
 pdfauthor={Muhammad Meeran},
 pdfsubject={Contributor-initiated research with AI-generated proofs and text},
 pdfkeywords={weighted LIS, Monge matrices, bit reversal, semi-local sequence comparison}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\gain}[1]{\textcolor{accent}{\textbf{#1}}}

\newcommand{\rev}{\operatorname{rev}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\D}{\Delta}
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\small\bfseries THEORETICAL COMPUTER SCIENCE}\hfill
{\small Version 2\quad 4 January 2027}\par
\vspace{3pt}
{\color{accent}\hrule height 0.8pt}
\vspace{15pt}
{\raggedright\color{ink}\LARGE\bfseries Core Size of Weighted Range LIS\\[3pt]with Restricted Weights\par}
\vspace{12pt}
\noindent\textbf{Muhammad Meeran}\quad Independent researcher, United States\\[2pt]
\href{mailto:muhammadmeeran2003@gmail.com}{\small\texttt{muhammadmeeran2003@gmail.com}}
\par\medskip
\noindent{\small\textbf{Contribution.} Muhammad Meeran proposed the research idea. AI tools developed the proofs and wrote the text. Independent human verification is pending. Section~\ref{sec:provenance} describes the work in detail.\par}
\medskip
\noindent{\small\textbf{Abstract.} Give the positions of a permutation weights $1,\ldots,n$ in order. For every interval, record the maximum weight of a strictly increasing subsequence. We construct permutations for which the resulting score matrix has $\Omega(n\log n)$ nonzero adjacent mixed differences. In a bit-reversal permutation, changing both endpoints of an interval can make a heavier choice possible when neither change alone suffices. This happens at logarithmically many scales. Counting labels created by Korogi's ordered merges gives a matching upper bound for arbitrary positive weights. For positive integer weights of mean at most $W$, the worst-case count is $\Theta(n\log(1+\min\{n,W\}))$. The same order holds when every weight is at most $W$. The key estimate bounds the number of differences that reach a given positive threshold for real weights. Lean verifies explicit finite bounds for all three results.\par}
\medskip
\noindent{\small\textbf{Keywords.} Weighted longest increasing subsequence, Monge matrices, bit reversal, semi-local sequence comparison.\par}

\section{Introduction}

Suppose a sequence is read from left to right. Upon reading a new item, how many earlier starting positions lose some of the benefit of keeping their first item? For longest increasing subsequences (LIS) with unit weights, at most one starting position does. For weighted subsequences, even a single item can cause linearly many losses. Take an increasing sequence of unit items and append a new minimum heavier than all of them together. Every earlier starting position loses its entire unit benefit. The issue is how often such losses can occur over the whole sequence.

Number the items from $0$ to $n-1$. Item $i$ has key $a_i$ in a totally ordered set and positive weight $w_i$. Let $F(i,j)$ be the greatest weight of a strictly increasing subsequence in $[i,j)$, with the empty subsequence allowed. Write
\begin{equation}\label{eq:delta}
 \D(i,j)= F(i,j)+F(i+1,j+1)-F(i+1,j)-F(i,j+1),\qquad 0\le i<j<n.
\end{equation}
This is the drop in $F(i,j)-F(i+1,j)$ on admitting $j$. These drops are nonnegative. Let $Z$ count the pairs with $\D(i,j)>0$. Their positions and values form the off-diagonal part of the Monge core, up to sign. Giving a drop of size $k$ a single entry, even when $k$ is large, is essential to the problem.

\begin{theorem}\label{thm:main}
For arbitrary positive real weights, $Z\le n\ceil{\log_2 n}$ for $n\ge1$. For every sufficiently large $n$, a permutation with $w_i=i+1$ has $Z=\Omega(n\log n)$.
\end{theorem}

\begin{theorem}\label{thm:mean}
Let $n\ge2$ and $W\ge1$. Over all inputs with positive integer weights of arithmetic mean at most $W$, the maximum of $Z$ is
\[
 \Theta\bigl(n\log(1+\min\{n,W\})\bigr).
\]
The same estimate holds with the maximum weight in place of the mean.
\end{theorem}

For example, allowing mean weight $(\log n)^{10}$ gives order $n\log\log n$. Allowing $n^\varepsilon$ for fixed $\varepsilon>0$ already gives order $n\log n$. These are worst-case statements. On increasing keys every interval takes all its items and $Z=0$ regardless of the weights.

\paragraph*{Where the question arises.}
Gawrychowski, Gorbachev and Kociumaka~\cite[p.~74:4]{esa} studied core-sparse Monge multiplication. Their full version~\cite[Appendix B.1, pp.~30--31]{ggk} explains how a truly subquadratic core bound would help weighted range LIS and why the general product estimate alone yields only a quadratic bound in that recursion. Korogi~\cite[Theorem~1.1]{korogi} obtained $O(n\log^2 n)$ preprocessing and $O(\log n)$ score queries without a core bound. Koo and Moschetti~\cite[Section~1.3, p.~6]{km} describe a linear core bound as a sufficient condition for one approach to their weighted staircase problem. We make no priority claim for the unrestricted worst-case order. Our focus is the prescribed weight sequence and the dependence on the weight budget. Listing one entry per positive cell can therefore require $\Omega(n\log n)$ output records. This observation gives no lower bound on the cost of an implicit query index and does not answer their separate time question in Section~1.4.

\paragraph*{Prior representations.}
Comparing a permutation with its sorted copy gives a semi-local longest common subsequence (LCS) instance~\cite[Sections~6.1 and~8.1]{tiskin}. Russo~\cite[pp.~96--101]{russo} counts nonzero mixed differences and shares transition trees between rows in Monge products. Carmel, Tsur and Ziv-Ukelson~\cite[pp.~17:2--17:4]{cpm} study all-scores matrices in alignment grids with additional long edges. These settings motivate counting changes, but a worst-case example for abstract matrices need not be realisable by one weighted permutation.

There is also an exact weighted interpretation. In the base routine of Buhler et al.~\cite[Lemma~1 and Corollary~1, pp.~375--377]{buhler}, compare the ranked sequence with its sorted copy, assigning the item weight to each exact match and zero elsewhere. The final-row horizontal increment is $M_j(i)=F(i,j+1)-F(i,j)$. For integer weights the threshold for level $s$ is the first start at which $M_j$ reaches $s$. Exactly $\D(i,j)$ levels first reach their threshold at $i+1$. Thus $Z$ counts distinct attained thresholds after excluding the baseline start zero. Counting with multiplicities gives at most $\sum_i w_i$. Equivalently, replacing each symbol in both strings by a run of $w_i$ copies gives unit differences whose sums on pairs of whole runs are the original differences. Theorem~\ref{thm:mean} bounds how many such pairs are occupied.

Gorbachev and Kociumaka~\cite[Lemmas~4.9 and~4.13]{gk} bound integer bounded-difference cores and give a construction preserving values up to a cap. Gorbachev~\cite[Theorem~1.8 and Lemma~7.5]{approx} gives a logarithmic dependence on the value range for a Monge approximation that can move density within rectangles. Here we count the exact original entries. Moschetti, Polak and Schmidt~\cite[Fact~22 and Theorem~24]{mps} give an unweighted estimate and a weighted reduction whose extra interval sum cancels from~\eqref{eq:delta}. For weighted chains in three-sided rectangles, see the index of di Gravina and Di Gregorio~\cite[Theorem~5.1]{gravina}.

\paragraph*{Proof ideas.}
The asymptotic upper bound in Theorem~\ref{thm:main} follows by counting labels created by Korogi's merges~\cite[Lemmas~3.2 and~5.1, Algorithm~3]{korogi}. The lower bound uses bit reversal, a familiar source of alternations in search-tree analysis~\cite[Definition~26 and Fact~27, pp.~15--16]{lw}. Alternations alone do not compare the four optimal weights. We exhibit a latest feasible choice at each layer of a chain and prove that all those choices are compatible. The two endpoint changes jointly unlock one choice that neither change alone permits. Late blocks in the \emph{same} permutation make the rewards large enough to force all layers, while preserving their exact consecutive values.

Repeating short copies of the permutation proves both lower bounds in Theorem~\ref{thm:mean}. For the upper bound under a mean constraint, we bound how many pairs of small blocks can interact across a long distance. Within each pair we pay for changes of local marginals only once across all opposite blocks. For the rest, different optimal chains use disjoint sets of pairs of selected items. Two sums of squares turn this disjointness into a sublinear estimate per block pair.

\section{Marginals and ordered merges}\label{sec:upper}

Break key ties by decreasing position and replace the keys by their distinct ranks $1,\ldots,n$. An increasing chain can then use at most one item of any original key. In a grid with free east and north edges, insert the diagonal from $(i,a_i-1)$ to $(i+1,a_i)$ of reward $w_i$. The optimum from $(i,0)$ to $(j,n)$ equals $F(i,j)$. Paths realising $F(i,j+1)$ and $F(i+1,j)$ meet by planar order, including when $j=i+1$. Exchanging tails proves $\D\ge0$. Telescoping gives
\[
 \sum_{i<j}\D(i,j)=\sum_i w_i-F(0,n).
\]
Each row and each column has total mass at most its item's weight. In particular unit weights give $Z=n-F(0,n)$.

To compare with the square matrix of~\cite[Definition~2.5 and Appendix~B.1]{ggk}, give each backward horizontal step reward $-P$, with $P>\max_i w_i$. A horizontal excursion returning to the same column can be replaced by vertical motion, since each forward diagonal in the excursion requires a compensating backward step. Thus forward optima use no backward steps. In the reverse triangle the optimum is $-P(i-j)$ for $i>j$ since the excess backward horizontal steps are unavoidable. Thus the density of the negated score is $\D$ above the diagonal, $P-w_i$ on it and zero below it. The full core has $Z+n$ entries.

\begin{lemma}\label{lem:labels}
On $m\ge 1$ items, $Z\le m\ceil{\log_2 m}$. A bound of $O(m\log(2+m))$ holds for the total number of strict rises of all left marginals of suffix scores as the allowed key prefix grows one key at a time.
\end{lemma}
\begin{proof}
For endpoint $p$ let $H_p(s)$ be the optimum required to end at $p$ with start at least $s$, extended by zero for $s>p$. A set of endpoints has the pointwise maximum of their vectors, with empty maximum zero. By Korogi's ordered merge lemma~\cite[Lemma~3.2]{korogi}, merging two sets separated in key order copies a prefix from the higher set and a suffix from the lower. Ties may go to the lower set. This single crossing follows from exchanging paths to the two endpoint diagonals when the higher key occurs earlier. When it occurs later, it can simply extend the lower endpoint. More explicitly, for a lower endpoint $p$ and higher endpoint $q<p$, the paths from $s<s'\le q$ to the respective heads of the diagonals at $p,q$ must intersect by boundary order. Each optimum to such a head uses its diagonal, since without it the chain could append that item. Exchanging gives
\[
 H_q(s)-H_p(s)\ge H_q(s')-H_p(s').
\]
Beyond $q$ the higher endpoint cannot win. At the first failure of strict victory over the lower set, a lower maximiser there defeats every higher endpoint thereafter. If both values vanish they remain zero.

Process positions in order using a balanced tree on key ranks. Use starts $s=0,\ldots,m$, including a trailing zero. For $p$, merge the previously inserted smaller ranks from $O(\log(2+m))$ canonical subtrees. Add $w_p$ to starts $s\le p$ to obtain $H_p$, then update the ancestors of its leaf. This is the merge count of~\cite[Lemma~5.1 and Algorithm~3]{korogi}.

Label each positive adjacent difference of each vector by its start and value. A splice can create at most one new label, at the join. The prefix addition creates only $(p,w_p)$. At the root the marginal at any fixed start, once inserted, never increases by~\eqref{eq:delta}. Each strict drop consumes a preceding positive label that cannot pay again. To count splices more precisely, at each ancestor of an inserted leaf there is at most one charge, and only if the opposite child is already occupied. On a right turn the left sibling can supply one piece of the smaller-rank query. The updated right child dominates the left everywhere, since the new item can extend every earlier lower endpoint whenever its score is positive. So the parent update needs no splice. On a left turn only the update may need a splice. The first visit to each of the $m-1$ internal nodes of a full balanced tree sees an empty opposite child. Thus at most $m\ceil{\log_2 m}-(m-1)$ splices and $m$ prefix additions introduce labels. At least one positive label remains at the final root, since the final singleton suffix has positive weight. This gives the stated bound.

For the second claim, merge the completed leaves in increasing rank order with $m-1$ further splices. The suffix marginals now never decrease, by exchanging paths with a common terminal column and different terminal heights. Charge each strict rise to its new label. Reversing time and ranks gives the corresponding bound for right marginals.
\end{proof}

\section{One permutation with many strict drops}\label{sec:lower}

Let $N=2^p$ and let $\rev_N$ reverse the $p$ bits of an index, retaining leading zeros. The target input uses keys $\rev_N(i)$ and weights $i+1$. The construction exploits two different features of this order. Bit reversal makes increasing chains short inside a square block, and the last few bits determine which points can succeed one another on a longest chain.

\subsection{What alternations alone can give}

It is instructive to change the rewards temporarily. We give a reduction from the record alternations underlying the funnel bound for binary search trees~\cite[Definitions~13--14]{lw}. This explains why the restriction on weights in Theorem~\ref{thm:main} is useful.

Scan the future of each $i$. Record an $L$ for a new largest key below $a_i$, and an $H$ for a new smallest key above $a_i$. Discard all other items. For $i<N/2$ and $0\le r\le p-2$, the item $i+2^r$ sets a record. Indeed its key and $a_i$ have the same leading $r$ bits and no intervening key has that prefix. The record is $H$ if bit $r$ of $i$ is zero and $L$ otherwise. A zero followed by a one in consecutive bit positions, read from low to high, forces an adjacent $HL$ somewhere between the corresponding records. These transitions occupy disjoint gaps. Summing over $i<N/2$ gives at least $(p-2)N/8$ occurrences.

Give each of the $N$ items weight $2^{a_i}$. With any key cutoff $z$, the greedy chain that takes the first eligible item and then successive larger eligible items is optimal. Indeed, skipping the first can gain only smaller keys before the first selected larger one, and all smaller weights together are worth less. For $z\ge a_i$ the marginal of keeping $i$ in the suffix restricted to keys at most $z$ is therefore $2^{a_i}$ minus the weights of the $L$ records before the first $H$ record of key at most $z$, or all $L$ records if there is no such $H$. The greedy chains coincide from that record onwards, if it exists. Lowering $z$ past the key of an $H$ immediately followed in the record list by an $L$ strictly decreases the marginal.

To realise these cutoffs as interval ends, append one item of key $z+1/2$ for $z=N-1,N-2,\ldots,-1$ in this order. Starting from zero, increase the appended weight by $2^N$ at each step. The appended keys decrease, so a chain uses at most one of them. The latest one is compulsory on every relevant suffix and cancels from the marginal. Each recorded decrease now gives an actual strict cell. This deduction uses exponential weights and extra items. We return to the original $N$ positions and $w_i=i+1$ for the rest of the construction.

\subsection{A square block and its four windows}

Let $m=2H$ be a power of two, $H\ge8$, $m^2\le N$. Block $b$ starts at $bm^2$ and has $m^2$ items. Identify an item by its column $x$ and row $y$, both in $[0,m)$. Its local position and its key rank within the block, starting at zero, are
\[
 xm+\rev_m(y),\qquad ym+\rev_m(x).
\]
Indeed the high bits specifying $b$ become a common low suffix of the keys. Take odd columns $t,t+d<m$ with $H\le d\le 3H/2$. Consider
\[
 i=bm^2+tm,\qquad j=bm^2+(t+d)m+H-1,\qquad
 F_{ef}=F(i+e,j+f)\quad(e,f\in\{0,1\}).
\]
Write $a=x-t$, $h=\ceil{y/2}$ and $c=y\bmod 2$, so $y=2h-c$. The window uses columns $0\le a\le d$. In the first it requires $y\ge e$. In the last it requires $c=0$ and $h+2\le H+f$. In fact the first $H$ positions of that column have even rows and the last of these positions has row $m-2$. In particular $j$ is excluded when $f=0$.

\begin{samepage}
\begin{lemma}\label{lem:layers}
The layer $s=a+h$ increases strictly along a chain and lies in $[e,d+H)$. On each such layer, allow $0\le a\le d$ and $c\in\{0,1\}$, requiring $c=0$ if $a=d$. Take the largest label $2a+c$ satisfying
\begin{equation}\label{eq:pass}
 a+\ceil{a/2}+c\le s+e,\quad 3a+H+c\le s+2d+2f.
\end{equation}
With $y=2(s-a)-c$ these choices give a chain in the window. On every layer its position is at least as late as that of any chain meeting all layers.
\end{lemma}
\end{samepage}

\begin{proof}
Both column and row are nondecreasing on a chain. The only possible increase of row at fixed $h$ is from odd to even, which reverses time in one column. This proves strict rise, and the two boundary conditions give the range. Within one layer labels order the points by time, since even rows precede odd rows in a column.

\emph{Necessary inequalities.}
A chain meeting all layers takes steps of two types. A horizontal step increases $a$ by one at fixed $h$. It either takes $c=1$ to $c'=0$ or keeps $c$ unchanged. In the latter case equal rows require $a$ odd, since $\rev_m(t+a)<\rev_m(t+a+1)$ precisely when $t+a$ is even. A vertical step increases $h$ by one at fixed $a$. Comparing the two low bits of the rows in reverse order gives exactly
\[
 (c,c')=(0,1),\qquad (1,1)\text{ with }h\text{ odd},\qquad
 (0,0)\text{ with }h\text{ even}.
\]
These moves make $\ceil{a/2}+c-h$ nonincreasing. At layer $e$ this expression is at most $e$, proving the first numerical test.

For the other direction let $\pi=c+((h-c)\bmod 2)$ count the ones in the two low bits of $y$. Along a vertical step $\pi$ increases by one. On a horizontal step it falls by at most two. Thus $2a+H+\pi-h$ is nondecreasing. At layer $d+H-1$ the only possibilities for $(a,h,c)$ are $(d-1,H,1)$ and, if $f=1$, $(d,H-1,0)$. Substitution bounds this expression by $2d+2f$. Since $\pi\ge c$, we obtain the last test of~\eqref{eq:pass}.

\emph{Simultaneous attainment.}
The maximal column and bit prescribed by the tests are
\begin{align*}
 a&=\min\{d,\floor{2(s+e)/3},\floor{(s+2d+2f-H)/3}\},\\
 c&=\mathbf{1}\{a<d,\ P>0,\ Q>0\},\\
 P&=s+e-a-\ceil{a/2},\qquad Q=s+2d+2f-H-3a .
\end{align*}
Here $P,Q$ are nonnegative slacks. The choice always exists. We give the boundary details since formal labels can otherwise represent points outside the square. We have $h=s-a\ge0$ and if $h=0$, then $s=a\ge e$ gives $\ceil{a/2}\ge e$ and thus $P=0$, forcing $c=0$. At $a=0$ we have $h=s\ge e$, so $y\ge e$. At $a=d$, the last test yields $h\ge H-2f$, while $s<d+H$ yields $h\le H-1$. This forces $f=1$, $h=H-1$ as required. If $a<d$ and $h\ge H$, then $P\ge H-\ceil{(d-1)/2}\ge2$ and $Q=h-H+2(d-a)+2f\ge2$. Unless $h=H$, $a=d-1$ and $f=0$, column $a+1$ would pass with bit zero. In the exceptional case $c=1$, giving $y=2H-1$.

It remains to check consecutive choices. As $s$ increases by one the column stays put or advances by one. For an advance at least one test at the new column is tight, hence $c'=0$. If $c=0$ then $Q\ge2$ was needed for the advance, so $P=0$ and the first test permits the advance only for odd $a$. These are legal horizontal steps. If the column stays put it is below $d$, since $d$ occurs only on the last layer. Both slacks rise by one, so $c'=1$. If $c=1$ already, failure to advance requires $Q=1$ since $P\ge1$ suffices for the left test at $a+1$ on the next layer. Hence $h$ is odd. Both cases give a legal vertical step. The chain attains the latest possible position everywhere.
\end{proof}

\subsection{Why the four optima do not cancel}

\begin{lemma}\label{lem:strict}
If $b\ge d+H$, then $\D(i,j)>0$.
\end{lemma}
\begin{proof}
Every weight in the block equals $bm^2+1$ plus a local offset in $[0,m^2)$. Even the combined offsets on a chain are less than $(d+H)m^2$. Losing a layer is therefore strictly worse than filling every layer. Among full chains the latest choices of Lemma~\ref{lem:layers} maximise the weight term by term. This argument requires no choice between tied optima.

Layer zero, present only when $e=0$, contributes the same item to $00$ and $01$. On every common layer the labels passing~\eqref{eq:pass} form an initial segment. The $00$ segment is the intersection of those for $10$ and $01$, and $11$ contains their union. Thus the weight for $00$ is the smaller of the two middle weights and the weight for $11$ is at least the larger. Each layer contributes nonnegatively to $F_{00}+F_{11}-F_{10}-F_{01}$.

For strictness put $D=2d-H$, $a_*=\ceil{2D/3}$ and $s_*=a_*+\ceil{a_*/2}-1$. We have $1\le a_*\le d$ since $d\le 2H$, and $1\le s_*<d+H$ since $\ceil{d/2}\le H$. For $(a_*,0)$ the deficit in the left test before adding $e$ is one. The deficit in the right test before adding $2f$ is
\[
 3a_*+H-s_*-2d=\floor{3a_*/2}+1-D\in\{1,2\}.
\]
This label passes only for $11$. The latest $11$ item on this layer is strictly later than both middle choices and therefore strictly heavier.
\end{proof}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{3.25pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}l*{18}{c}r@{}}
\toprule
\textbf{Layer} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & \gain{11} & \gain{12} & \gain{13} & \gain{14} & 15 & 16 & 17 & Score \\
\midrule
\textbf{00} & 0 & 1 & 2 & 4 & 5 & 6 & 8 & 9 & 10 & 12 & 13 & \gain{14} & \gain{16} & \gain{17} & \gain{17} & 18 & 19 & 19 & 149,339 \\
\textbf{10} & $-$ & 2 & 4 & 5 & 6 & 8 & 9 & 10 & 12 & 13 & 14 & \gain{15} & \gain{16} & \gain{17} & \gain{17} & 18 & 19 & 19 & 141,235 \\
\textbf{01} & 0 & 1 & 2 & 4 & 5 & 6 & 8 & 9 & 10 & 12 & 13 & \gain{14} & \gain{16} & \gain{17} & \gain{18} & 19 & 20 & 20 & 149,373 \\
\textbf{11} & $-$ & 2 & 4 & 5 & 6 & 8 & 9 & 10 & 12 & 13 & 14 & \gain{16} & \gain{17} & \gain{18} & \gain{19} & 19 & 20 & 20 & 141,302 \\
\midrule
\textbf{Gain} & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & \gain{8} & \gain{13} & \gain{8} & \gain{4} & $\cdot$ & $\cdot$ & $\cdot$ & \textbf{+33} \\
\bottomrule
\end{tabular}
\caption{Optimal chains for $p=14$, $m=16$, $b=32$, $t=1$, $d=10$. The entries are labels $2a+c$. The gain row records the contribution in weight units, with dots for zero. Only $11$ reaches label 16 on layer 11. An AI-generated script computed the table and checked the four scores by endpoint dynamic programming.}\label{tab:layers}
\end{table}

An early block can fail. With $p=14$, $m=16$, $t=1$, $d=8$ and $b=0$, the scores in order $00,10,01,11$ are $1481,1481,1560,1560$, so the drop vanishes. For the later block in Table~\ref{tab:layers}, the marginal of the first item falls from $149339-141235=8104$ to $149373-141302=8071$. This accounts for one strict cell of mass 33.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound is Lemma~\ref{lem:labels}. For the lower bound take every power of two $m\ge16$ with $4m^3\le N$. Use all $N/(2m^2)$ blocks in the second half. Then $b\ge2m>d+H$. Choose odd $t$ in $[0,m/8)$ and odd $t+d$ in $[5m/8,3m/4)$. There are $m/16$ choices of each and all satisfy the hypotheses. The resulting pairs are distinct since the block and both columns can be read from their positions. Each scale gives $N/512$ strict drops. Distances $j-i$ lie in $[m^2/2,m^2)$, disjoint across scales. In fact, for $p\ge14$ the scales $m=2^r$ run from $r=4$ through $\floor{(p-2)/3}$. This gives at least
\[
 \frac{N}{512}\bigl(\floor{(p-2)/3}-3\bigr)
\]
distinct strict cells on the same permutation. For arbitrary $n$, take $N=2^{\floor{\log_2 n}}$ and append the remaining larger keys in order, keeping $w_i=i+1$. The four intervals of every witness stay inside the prefix.
\end{proof}

\section{The cost of large differences}\label{sec:weights}

We prove a stronger upper bound which also applies when weights have no common unit. Let $\mu=\sum_i w_i$ and let $Z_\tau$ count the cells of mass $\D(i,j)\ge\tau$.

\begin{theorem}\label{thm:threshold}
For positive real weights and $\tau>0$,
\[
 Z_\tau=O\left(\min\left\{\mu/\tau,\ n\log\bigl(2+\min\{n,\mu/(n\tau)\}\bigr)\right\}\right).
\]
\end{theorem}

Divide all weights by $\tau$. Throughout this section $w_i$, $\mu$, $F$ and $\D$ refer to the scaled instance. Form the ordered graph of edges $(i,j)$ with $\D(i,j)\ge1$. Set $K=\max\{1,\ceil{\mu/n}\}$. Our task is to bound the number of edges by $O(n\log(2+K))$. A bound of $O(nK)$ follows just by summing mass. An obstacle to improving it is that even a partial permutation of unit events need not remain sparse after grouping endpoints. For instance, with $W$ groups of $W$ sources and as many target groups, send source $aW+b$ to target $bW+a$ for $0\le a,b<W$. All $W^2$ pairs of groups are occupied. We first isolate an extra property of events that come from increasing subsequences.

\subsection{An inequality across a cut}

For a consecutive vertex block $A$, consider the edges from $A$ to its right. Order them by \emph{strict} increase in both coordinates. The outgoing rank $\rho_A(e)$ is the maximum number of edges in a chain ending at $e$. For edges entering $A$ from the left the incoming rank is the maximum chain length starting at $e$. Write $w(A)=\sum_{i\in A}w_i$.

\begin{lemma}\label{lem:rank}
On either side, $\sum_e \rho_A(e)\D(e)\le w(A)$, where the sum is over the corresponding exterior edges. In particular their ranks sum to at most $w(A)$.
\end{lemma}
\begin{proof}
For outgoing edges we can omit all items before $A$. First take unit weights and retain all positive cells. We describe a simultaneous minimum-tail update for all starts, related to the threshold recurrences of~\cite[Equations~(3)--(4)]{buhler}. Store live position labels in slots indexed by increasing key, at most one per slot. Insert the current position $j$ at its key and sweep the occupied slots strictly above it, from low to high. Start with carry $-1$. At each slot write the smaller of its label and the carry, passing on the larger. Omit negative labels and discard the final carry.

For a start $\ell\le j$ keep labels at least $\ell$. Thresholding min and max gives Boolean AND and OR. On these occupied keys the operation inserts the new key and erases the first occupied larger one, if any. Inductively the keys are the least possible last keys for subsequences of lengths $1,2,\ldots$ in the current suffix. Indeed the new key extends the longest such subsequence ending below it and improves just the next minimum tail. Thus the final carry is at least $\ell$ exactly when the append fails to increase the suffix length. Subtracting this failure indicator at $\ell+1$ from that at $\ell$ gives $\D(\ell,j)$. Each positive cell therefore discards precisely its origin label.

In the live list let $q(u)$ be the longest strictly decreasing subsequence length starting at label $u$. We claim $\sum_u q(u)$ increases by at most one per insertion. The sweep cannot reverse an increasing pair of old labels. In fact, among the affected suffix only its successive left-to-right maxima $x_1<\cdots<x_r$ move. Each $x_i$ for $i<r$ moves to the former slot of $x_{i+1}$, and $x_r$ leaves. No surviving old $q$ can increase, since the new label is largest. Moreover
\[
 q_{\rm new}(x_i)\le q_{\rm old}(x_{i+1}).
\]
All smaller labels following the moved $x_i$ were already beyond $x_{i+1}$ and keep their order in any decreasing subsequence used here. Summing the losses from a record of maximum old $q$ to the discarded record pays at least that maximum. It equals the decreasing height of the old suffix, since the first element of a decreasing subsequence can be replaced by a preceding record if necessary. The inserted label contributes at most this height plus one. An empty suffix gives the claim immediately.

Just after $A$, all origins of crossing cells are live. For two such cells with $i<k$ and $j<l$, label $k$ must precede $i$ at the cut. Otherwise $i,k$ remain in increasing order until $i$ is discarded at $j$, impossible since $k$ would be a larger label in the swept suffix. A chain ending at $(i,j)$ therefore gives a decreasing subsequence starting at $i$, by reading its origins in reverse. The rank sum is at most the potential at the cut, hence at most $|A|$.

For integer weights replace each item by $w_i$ consecutive unit items with increasing consecutive ranks, retaining the order of the rank blocks. On intervals of whole blocks every touched block can be used in full. Each original cell is the sum over its rectangle of unit cells by telescoping. Any chain ending at this cell lifts to a chain ending at \emph{any} of its positive unit cells, because both block indices strictly increase. This proves the mass-weighted inequality. Scale to rationals. For reals approximate by positive rationals, keeping the original finite edge set fixed. All its masses stay positive by continuity, and using a subset can only lower the ranks. Pass to the limit. Reversing positions and key order proves the incoming claim.
\end{proof}

The inequality is sharp at every depth $k$. With unit weights concatenate the rows $(1,\ldots,L)$ for $L=k,k-1,\ldots,1$ to form $A$, then the rows $(L,\ldots,k)$ in the same order to form $B$. For each $L$ pair the first position of its row in $A$ with the last of its row in $B$. For each such pair $(i,j)$ the scores $F(i+e,j+f)$ in order $00,10,01,11$ are $k,k-1,k,k$. Indeed, $00$ uses the left row and the preceding right row, while $11$ uses the next left row and the right row, treating missing rows as empty. In $10$ a full chain would have to take $1,\ldots,L$ on the left, since the unfinished right row lacks $k$. Once the initial $1$ is removed, no later left row reaches $L$. Deleting that item from the $00$ chain still gives $k-1$. Thus the $k$ edges form a strict chain of total rank at least $k(k+1)/2=|A|$, forcing equality.

Both coordinates must increase strictly. For decreasing keys of weights $2,1,2$, the two unit drops from position zero would have weak ranks one and two, exceeding its budget of two. The same holds for the two drops into position two.

\subsection{Counting interacting blocks}

We use the following elementary consequences for a simple ordered graph. Suppose vertex budgets are nonnegative, sum to at most $nK$, and the exterior rank sums on each side of every consecutive block are bounded by its budget. Arbitrary subsets of edges inherit the inequalities.

\begin{lemma}\label{lem:blocks}
Suppose a partition into $N_f$ fine intervals refines a partition into coarse intervals. Let $C$ count occupied pairs of distinct coarse intervals. Retain only edges between coarse intervals with both exterior ranks in their respective coarse intervals at most $k$. These edges occupy at most $2k^2(N_f+C)$ pairs of fine intervals. Furthermore the original graph has at most $512nK^{2/3}$ edges for integer $K\ge1$.
\end{lemma}
\begin{proof}
In a fixed coarse source and at one outgoing rank, list edges by increasing origin, breaking ties by decreasing target. Targets are nonincreasing since strict increase would raise the rank. The fine source index and coarse target index thus move monotonically. The number of pairs they visit is at most the number of fine intervals in the source plus its number of coarse neighbours to the right. Summing gives at most $k(N_f+C)$ incidences of fine sources with coarse targets. The reverse argument bounds incidences of coarse sources with fine targets. Within a coarse pair with $x$ participating fine sources and $y$ fine targets, each outgoing rank visits at most $x+y$ fine pairs. Summing proves the first assertion.

For the second assertion induct on $n$ for all $K$ simultaneously. Within disjoint intervals of size at most $T=(32K)^6$ recursively halve each interval. At each depth the edges crossing the splits with left ranks above $\ceil{\sqrt K}$ cost at most $n\sqrt K$ by disjoint budgets. At any lower rank the monotone list has length at most the parent size, since consecutive distinct edges must change an endpoint. The internal cost is at most
\[
 3n\sqrt K\,\ceil{\log_2 T}
 \le 3n\sqrt K(31+6\log_2 K)\le165nK^{2/3},
\]
using $\log_2 K\le4K^{1/6}$. This covers $n\le T$. Otherwise take blocks of length $T$ with a possibly shorter final block. Contract them, summing budgets and keeping one representative per occupied pair, with loops removed. Every strict chain lifts to the chosen representatives. Thus the contracted graph satisfies both rank inequalities with parameter $TK$, since $\ceil{n/T}TK\ge nK$. Induction gives
\[
 C\le 512(2n/T)(TK)^{2/3}\le n.
\]
Take singleton fine intervals and $k=\ceil{K^{1/3}}$. High exterior ranks cost at most $2nK/k$, and the first assertion bounds the rest by $8K^{2/3}(n+C)$. Adding the internal cost closes the induction.
\end{proof}

\subsection{Which chains can share selected items?}\label{sec:packing}

Fix a partition into intervals of at most $L$ items. Call a pair $A=[a,b)$, $B=[c,d)$ with $b\le c$ a tile. We consider cells $i\in A$, $j\in B$. A chain is chosen for each window by maximising its score and breaking ties by the greatest sum of $2^p$ over selected positions $p$. This tie rule is only for the proof. It gives a unique selection and is consistent on subchains with fixed boundary items, by replacement.

At a cut $z$ take the last rank selected strictly before $z$, or zero if there is none. These heights are nonincreasing as either endpoint of the window increases. To see this, compare chosen chains $S,T$ on $[s,t),[s',t')$ with $s\le s'$ and $t\le t'$. At $s'$ the height of $T$ is at most that of $S$ when the intervals overlap. If $T$ ever leads, take a maximal consecutive run of cuts in the overlap with $T$ strictly ahead. Exchange the selections starting with the item where $T$ jumps ahead and ending just before $S$ catches up, or at $t$ if it never does. At entry each incoming piece fits the new prefix. At exit the catching item of $S$ exceeds the preceding height of $T$, and the continuation of $T$ fits the lower height of $S$. With no catch only $T$ continues. Both selections change, preserving the sum of primary scores and of tie scores, contradicting optimality and uniqueness. The argument works also for prefixes required to end at the same selected item, or suffixes starting just after a common selected item with its rank as initial height.

Write $F_{ef}=F(i+e,j+f)$ and let $X_{ef},Y_{ef}$ be the heights at $b,c$ in this window. Put
\begin{align*}
 U_s(q)&=\text{optimum on }[s,b)\text{ with ranks }\le q,&
 g(q)&=U_i(q)-U_{i+1}(q),\\
 V_t(q)&=\text{optimum on }[c,t)\text{ with ranks }>q,&
 r(q)&=V_{j+1}(q)-V_j(q).
\end{align*}
By planar exchange $g$ is nondecreasing and $r$ nonincreasing. Splitting an optimal chain at its actual height gives an optimal piece on either side under the corresponding rank constraint. In particular, evaluating $10,01$ through the cuts of $00,11$ respectively at $b$, and through those of $11,00$ respectively at $c$, gives
\begin{equation}\label{eq:local}
 \D(i,j)\le g(X_{00})-g(X_{11}),\qquad
 \D(i,j)\le r(Y_{11})-r(Y_{00}).
\end{equation}

Charge a cell locally if $g(X_{e0})\ne g(X_{e1})$ for either $e$, or $r(Y_{0f})\ne r(Y_{1f})$ for either $f$. For fixed $i,e$ the comparisons walk along a nonincreasing sequence of heights as $j$ increases. Even across different target blocks the cut $b$ stays fixed, so the jumps crossed are disjoint. Similarly for fixed $j,f$ at $c$. Each jump pays at most twice. By Lemma~\ref{lem:labels} the total local cost over \emph{all} tiles is $O(n\log(2+L))$.

\begin{lemma}\label{lem:unique}
For each remaining edge choose its outer chain on $[i,j+1)$. It contains $i$ and $j$. Within one tile no two such chains share both a selected item in $A$ and a selected item in $B$.
\end{lemma}
\begin{proof}
Put $u=X_{01},v=Y_{01},x=X_{10},y=Y_{10}$. The unchanged comparisons and~\eqref{eq:local} give
\[
 g(u)\ge\D(i,j),\quad r(v)\ge\D(i,j),\quad x<u,\quad y>v.
\]
The positive contributions force both endpoints on the chosen outer chain, since its two restricted pieces are optimal. The strict height orders also imply $b<c$.

Let $G(s,t)$ be the best score with cuts $u,v$, meaning $U_s(u)$ plus a fixed best middle score on $[b,c)$ with ranks in $(u,v]$, plus $V_t(v)$. Define $J$ analogously using $x,y$. Both are feasible for all $s\le b$, $t\ge c$, and $J(i+1,j)=F_{10}$, $G(i,j+1)=F_{01}$. We have
\[
 F_{00}-F_{10}\le g(X_{00})=g(u),\qquad
 F_{11}-F_{10}\le r(Y_{11})=r(v).
\]
Since $G(i,j+1)-G(i+1,j)=g(u)+r(v)$, it follows that
\[
 J(i+1,j)-G(i+1,j)\ge\D(i,j)>0.
\]
This advantage persists when the start increases and the end decreases within the tile. Indeed increasing $s$ changes $J-G$ by $g_s(u)-g_s(x)\ge0$, with $g_s=U_s-U_{s+1}$. Decreasing $t$ gives $r_{t-1}(v)-r_{t-1}(y)\ge0$, with $r_{t-1}=V_t-V_{t-1}$.

Suppose $(i,j)$ and $(k,l)$ share their outer height pair, with $i\le k$. For $i=k$, $j<l$, monotonicity gives $Y_{01}(i,j)\ge Y_{10}(k,l)>Y_{01}(k,l)$. For $i<k$, $j\le l$, we have $X_{01}(i,j)>X_{10}(i,j)\ge X_{01}(k,l)$. In the remaining case $i<k$, $j>l$, the strict advantage at $(k,l+1)$ rules out the shared pair. Finally two shared items on opposite sides determine the selected subchain between them, fixing both heights.
\end{proof}

\subsection{A packing bound for one tile}

\begin{lemma}\label{lem:moment}
Suppose $M$ remaining edges of a tile have no chain of more than $k$ edges strictly increasing in both coordinates. Put $A_0=w(A)$, $B_0=w(B)$. Then
\[
 M^4\le 16 k^2 A_0 B_0(A_0+B_0).
\]
If $A$ consists of a single item, $M(M+1)\le2B_0$, and symmetrically for $B$.
\end{lemma}
\begin{proof}
Let $\alpha,\beta$ be the contributions from $A,B$ on a chosen outer chain, respectively, with one pair per edge. By Lemma~\ref{lem:unique} the Cartesian products of the two selected sets are disjoint. Weighting each pair of items by the product of its two weights gives
\[
 P=\sum_{\rm edges}\alpha\beta\le A_0B_0.
\]
For $q$ in either block let $d_q$ count the chosen chains using $q$. Fix $q\in B$. The origins of those chains are distinct, since a repeated origin would repeat a pair with $q$. In increasing origin order, their heights $u$ at $b$ are nonincreasing by applying monotonicity to the chosen prefixes required to end at $q$. Thus for origins $i<i'$ in that list,
\[
 \alpha_i=U_i(u_i)\ge1+U_{i+1}(u_i)\ge1+U_{i'}(u_{i'})=1+\alpha_{i'}.
\]
Here the first inequality uses $g(u_i)\ge\D(i,j)\ge1$. The last contribution in the list is at least one as well. For fixed $p\in A$ the targets are distinct. In decreasing target order, for $j>j'$ the chosen suffixes following $p$ give $v_j\le v_{j'}$, hence
\[
 \beta_j=V_{j+1}(v_j)\ge1+V_j(v_j)\ge1+V_{j'+1}(v_{j'})=1+\beta_{j'}.
\]
Again the last contribution is at least one. Summing the first progression with weights $w_q$ gives $\sum_{q\in B} w_qd_q(d_q+1)\le2P$, since the sum of $w_q\alpha$ over selected $q$ on a chain is $\alpha\beta$. The second gives the same bound on $A$. Cauchy--Schwarz yields
\begin{equation}\label{eq:sum}
 \left(\sum_{\rm edges}(\alpha+\beta)\right)^2
 =\left(\sum_{q\in A\cup B} w_qd_q\right)^2
 \le 4(A_0+B_0)P .
\end{equation}
If $A$ is a singleton all chains use it. Their selected sets in $B$ are disjoint, so the progression of $\beta$ values already proves the singleton claim.

Partition the edges into at most $k$ classes by the longest chain ending there. In each class list them by increasing origin and decreasing target at ties. Each edge $(i,j)$ contains the remainder of its class, including itself, in $[i,b)\times[c,j+1)$. The total mass there is
\[
 F(i,c)+F(b,j+1)-F(b,c)-F(i,j+1)
 \le F(i,j+1)-F(b,c)\le\alpha+\beta .
\]
The last inequality follows by deleting the ends of the chosen outer chain. As each retained edge has mass at least one, a class of size $m_r$ contributes at least $m_r(m_r+1)/2$ to the sum of $\alpha+\beta$. Thus $M^2\le k\sum_r m_r^2\le 2k\sum_{\rm edges}(\alpha+\beta)$. Squaring and using~\eqref{eq:sum} proves the result.
\end{proof}

\subsection{Putting the scales together}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Set $R=32K$, $L=R^{13}$ and $H=R^{45}$. The exponents come from two requirements. For the final packing estimate we need $L^{1/4}$ to absorb $K^{13/4}$. To keep the number of occupied coarse pairs below $n/L$, the contraction estimate requires $H^{1/3}$ to dominate $LK^{2/3}$. The powers 13 and 45 satisfy these requirements. Partition into coarse intervals of length $H$, truncating the last one. Edges internal to them cost $O(n\log(2+H))$ by Lemma~\ref{lem:labels}. If $n\le H$ this finishes the graph count. Otherwise contract coarse intervals as in Lemma~\ref{lem:blocks}. The number of occupied distinct coarse pairs satisfies
\[
 C\le512(2n/H)(KH)^{2/3}\le n/L.
\]
Discard edges of exterior rank above $K$ at either coarse endpoint. By Lemma~\ref{lem:rank} the cost is at most $2\mu/K\le2n$.

Refine each coarse interval greedily, taking the longest next block of length at most $L$ and weight at most $KL$. If the first item alone exceeds $KL$, take it as a singleton. Each disjoint consecutive pair of blocks within a coarse interval has combined length above $L$ or combined weight above $KL$. Thus there are at most $2n/L$ such pairs plus at most one unpaired block per coarse interval. Consequently $N_f\le6n/L$. Lemma~\ref{lem:blocks} bounds the number of occupied fine tiles by $14K^2n/L$.

Pay the local charges of Section~\ref{sec:packing} in total $O(n\log(2+L))$. Within each remaining tile, a strict chain has length at most $K$ by the outgoing coarse rank of its last edge. When both block weights are at most $KL$, Lemma~\ref{lem:moment} gives at most $32^{1/4}K^{5/4}L^{3/4}$ remaining edges. An oversized singleton opposite an ordinary block gives at most $\sqrt{2KL}$, and two singletons give at most one. The total remaining count is therefore
\[
 O\bigl((K^2n/L)K^{5/4}L^{3/4}\bigr)=O(n).
\]
This proves $O(n\log(2+K))$. Take the minimum with Lemma~\ref{lem:labels} and the total scaled mass bound, then undo the scaling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean}]
Apply Theorem~\ref{thm:threshold} at $\tau=1$, since all positive differences are integers. For the converse put $m=\floor{\min\{n,W\}}$. Use as many full copies as possible of the length-$m$ construction of Theorem~\ref{thm:main}, with disjoint rank ranges and weights restarting at one. Pad with unit items. Write $n=qm+s$ with $0\le s<m$. Since $q\ge1$, we have $s<m\le qm$, so $qm>n/2$. Each witness uses four windows wholly inside one copy. Translation preserves the order and the weights there, hence all four scores. The copies give $\Omega(qm\log m)$ distinct cells and the maximum weight is at most $W$. For $m$ below the absolute construction threshold use a decreasing permutation with unit weights, giving $n-1$ cells.
\end{proof}

\clearpage
\section{Verification and remaining questions}\label{sec:verify}

The supplementary files give finite inequalities for Theorems~\ref{thm:main}, \ref{thm:mean} and~\ref{thm:threshold}. The definitions use half-open windows and strict increases. A finite ordered input can be encoded by natural ranks, assigning equal keys the same rank. The real score table is specified by attained optima on every valid window. The declarations \texttt{Budget.attained} and \texttt{Budget.unique} establish existence and uniqueness on those windows.

\paragraph*{Unrestricted weights.}
In \texttt{Complete.lean}, \texttt{Study012.theorem1\_upper} gives $Z\le nh$ for every integer $h\ge0$ with $n\le2^h$. Taking the least such $h$ gives the stated upper bound. If $Z>0$, apply the rounding argument below at the smallest positive difference. All positive cells survive, so the integer upper bound applies. For $n\ge2^{40}$, \texttt{Study012.theorem1\_lower} gives a permutation with $w_i=i+1$ and $8192 Z\ge n\floor{\log_2 n}$. As in version~1, \texttt{Core.tight} uses scales $m=2^r$ with $5\le r$ and $4r+1\le p$. The sharper finite count of Section~\ref{sec:lower} uses additional scales and lies outside this certificate.

\paragraph*{Restricted weights.}
Put $R(n,k)=1+\floor{\log_2\min\{n,k\}}$ for positive integers $n,k$. For either budget in Theorem~\ref{thm:mean}, \texttt{Study012.theorem2} places the worst-case count between
\[
  n R(n,\floor W)/32768 \quad\text{and}\quad 9252\,n R(n,\floor W).
\]
The lower witness meets both constraints. The budget $W$ may be real. In proving the upper bound for the mean, the formalisation first allows $\floor W+1$, since rounding the mean constraint down could exclude valid inputs. This increases the logarithmic factor by at most two.

\paragraph*{Real thresholds.}
With $x=\mu/(n\tau)$, \texttt{Study012.theorem6} gives
\[
 Z_\tau\le\min\left\{\frac{\mu-F(0,n)}{\tau},\ 4626\,n R(n,\floor x+1)\right\}.
\]
Indeed $\min\{n,\floor x+1\}\le1+\min\{n,x\}$, giving the logarithmic order in Theorem~\ref{thm:threshold}. The constants in these certificates have not been optimised.

\paragraph*{How the formal proof differs.}
For $\lambda=3n/\tau$, replace each weight by $\floor{\lambda w_i}+1$. On each window the new optimum lies between $\lambda F$ and $\lambda F+n$, where $F$ is its old score. In~\eqref{eq:delta} just two terms are subtracted, so a difference of at least $\tau$ becomes at least $3n-2n=n$. The rounded total is at most $3n\mu/\tau+n$. Retaining the threshold $n$ is essential. Counting all positive cells after rounding would lose the dependence on $\tau$.

The formal proof processes a weight of $m$ by $m$ passes through a list of labels and derives the rank budget directly for the retained cells. It counts occupied block pairs over nested scales. For ties, it chooses an optimal nondecreasing height path of minimum height sum. An item earns its weight when the height crosses its key. Taking the pointwise minimum and maximum of two paths preserves the total number of crossings at each item. This gives the comparison at shared items by an exchange on the overlap. These arguments establish the bounds without certifying every intermediate claim of the proofs in Section~\ref{sec:weights}.

\paragraph*{Reproduction.}
With Lean 4.13.0, Lake, Git and Python~3, run \texttt{python3 check.py} in \texttt{anc/}. It fetches the pinned dependencies and mathlib cache, builds the proofs, replays the declarations with the same Lean kernel and runs the finite tests. For the proofs alone use \texttt{lake build}.

\paragraph*{Open questions.}
Can two positive rewards, with their ratio allowed to depend on $n$, give superlinear support on arbitrary permutations? A fixed rational ratio gives only linear support by scaling to integers. Also, what is the sharp leading constant of the maximum of $Z$ under the prescribed profile $w_i=i+1$? The layer argument counts only a subset of the strict cells.

\section{Research process and AI use}\label{sec:provenance}

\paragraph*{Human contribution.}
Muhammad Meeran proposed the research idea and requested tests of the bounds, a search for prior work and an analysis of restricted weights. He understands parts of the argument and personally checked the two marginal scores in the example in Table~\ref{tab:layers} by subtracting the reported window scores. His check was limited to this arithmetic. It did not establish optimality of the scores or verify the general proofs. Independent human verification remains pending.

\paragraph*{Mathematical work and writing.}
OpenAI's ChatGPT and Codex developed the arguments and wrote the manuscript. They compared the definitions of density, derived the upper bound from ordered merges, developed the bit-reversal construction and its layer tests, and derived the rank and packing estimates. They looked for counterexamples, including early blocks where the strict gain fails. The tools searched the literature, selected the citations and formatted the bibliography from arXiv, Crossref and Dagstuhl records. The literature comparison does not establish historical priority.

\paragraph*{Verification.}
The tools produced the Lean code and the Python tests and ran them locally. For Table~\ref{tab:layers}, a script compared the four scores with direct optimisation. A separate test computed path lengths in both directions in 180 windows to find the latest possible point on each layer of a maximum-length chain. It checked that these points formed one chain and attained the optimum weight. A third test enumerated increasing subsets of 105,129 small inputs to check the rank inequality. For this revision, Codex agents extended the Lean proofs and checked the assembly of the bounds. The accompanying Python test compares exhaustive optimisation with the integer label sweep on 40,596 inputs of length at most five, including repeated keys. It also checks the mass identity and both rank inequalities. These finite tests complement the proofs. The scope of the Lean result is given in Section~\ref{sec:verify}.

\end{document}